\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools,microtype}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\allowdisplaybreaks[2]
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\date{}
\newcommand{\Z}{\mathbb Z}
\title[Row-deletion audits for sparse ridge regression]{Constant-factor hardness and row-deletion bounds for sparse ridge regression}
\hypersetup{pdftitle={Constant-factor hardness and row-deletion bounds for sparse ridge regression},pdfauthor={Eren Ercan}}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
Approximating the largest change of a refitted regression contrast within a fixed relative tolerance is NP-hard even for identity ridge penalty, rational unit rows with four nonzero entries and a row Gram matrix arbitrarily close to the identity. In the tractable direction, we give a deterministic approximation scheme controlled by the width of the leverage graph after a low-rank correction. A complementary formulation works directly with sparse row overlaps. On a path, all budgets through $k$ cost $O(nk^2)$ operations in leverage coordinates. Random separation gives fixed-parameter algorithms on bounded-degree graphs.
\end{abstract}
\maketitle

\section{Reduction to principal systems}

Write $X\in\R^{n\times p}$ for the design, $y$ for the response and $\Omega\succeq0$ for a fixed penalty. Put
\[
 H=X^tX+\Omega\succ0,\qquad \beta=H^{-1}X^ty,\]\[
 K=XH^{-1}X^t,\quad r=y-X\beta,\quad q=XH^{-1}c .
\]
Thus $K$ is the hat matrix, $0\preceq K\preceq I$. Let $\beta_{-S}$ denote the refit after deleting rows $S$ with the same penalty. For all admissible $S$ assume $I-K_{SS}\succ0$. The normal equations give
\begin{equation}\label{eq:deletion}
 c^t(\beta-\beta_{-S})=q_S^t(I-K_{SS})^{-1} r_S=:D_K(S).
\end{equation}
Indeed, multiplying $H^{-1}X_S^t(I-K_{SS})^{-1}r_S$ by $H-X_S^t X_S$ gives $X_S^t r_S$. Positivity of the refit matrix is equivalent to the assumption by the singular values of $X_SH^{-1/2}$. Changing $q$ to $-q$ gives the other side of the contrast interval.

Moitra and Rohatgi \cite{MR} use low dimension for regression stability audits. Rubinstein and Hopkins \cite{RH} give efficient certificates with sharpness under distributional assumptions. Our parameter is the graph of nonzero cross-leverages after removing a given low-rank correction. In particular the rank of $K$ itself can be $n$. The method keeps the full inverse in \eqref{eq:deletion}. It produces one upper bound and a realizing deletion for each budget, with no sampling model.

\section{The structural guarantee}

Let the allowable budgets be $0,\ldots,k$ and define
\[
 M_j(K)=\max_{|S|=j}D_K(S),\qquad M_0(K)=0.
\]
For a symmetric proxy $L$ assume
\begin{equation}\label{eq:gap}
 \|L_{SS}\|_{\rm op}\le 1-\gamma
 \qquad (|S|\le k),\qquad 0<\gamma\le1.
\end{equation}
A bound for the whole matrix suffices. The restriction to principal systems also permits ordinary least squares. Suppose
\[
 L=A+UV^t,\qquad U,V\in\R^{n\times s},
\]
where $A$ is symmetric. The correction may be indefinite. The entries of the three factors $A,U,V$ are bounded in absolute value by $B\ge1$. The graph has an edge $ij$ for $i\ne j$ when $A_{ij}\ne0$.

\begin{theorem}\label{th:width}
Given a tree decomposition of this graph of width $w$ with $O(n(w+1))$ bags, for every $0<\epsilon\le1$ one can find simultaneously for $0\le j\le k$ sets $S_j$ of size $j$ with
\[
 D_L(S_j)\le M_j(L)\le D_L(S_j)+
       \epsilon\|q\|\|r\|/\gamma .
\]
The number of arithmetic operations and comparisons is at most
\[
 \left(\frac{2n(1+s)B}{\epsilon\gamma}\right)^{O(w+s+1)} .
\]
The same result holds with any given positive upper bounds on the two vector norms in place of those norms.
\end{theorem}

For example a banded cross-leverage matrix of bandwidth $w$ has a decomposition by consecutive windows of size $w+1$. The graph may also have vertices of arbitrary degree. The need to treat a high-degree vertex without putting all its neighbors in one bag is the main reason to retain partial sums in the algorithm.

\begin{proof}
The zero vector cases are immediate. By rescaling $q,r$ take $\|q\|,\|r\|\le1$. For a set $S$ the vector $z$, zero off $S$ and given by
\[
 z_S=\gamma(I-L_{SS})^{-1}r_S,
\]
has norm at most one and $q^tz=\gamma D_L(S)$.

\smallskip
\noindent\emph{Finite precision.}
Take $C=1+s(2B+1)$ and $h=1/\lceil64 n^2 C/(\epsilon\gamma)\rceil$.
Round $A,U,V$ to multiples of $h$ with errors at most $h$, retaining symmetry and zeros. Denote the resulting factors by hats and let $\widehat L=\widehat A+\widehat U\widehat V^t$. Entrywise expansion gives
$\|\widehat L-L\|_{\rm op}\le nCh\le\epsilon\gamma/(64n)$.
Choose a binary variable $a_i$ for membership in $S$ and a grid value $u_i\in [-1,1]\cap h\Z$ for each $i$, where $\Z$ denotes the integers. Require $u_i=0$ for $a_i=0$. When $a_i=1$ require
\begin{equation}\label{eq:local}
 |u_i-\gamma r_i-(\widehat A u)_i-\widehat U_{i,:}t|
       \le\epsilon\gamma/(4n),\qquad t=\widehat V^t u.
\end{equation}
Rounding $z$ on its support gives feasible values. Indeed the residual norm is at most
$3\sqrt n h+nCh\le\epsilon\gamma/(4n)$
by \eqref{eq:gap} on the selected support.
Conversely any feasible grid point has
\[
 \|(I-L_{SS})u_S-\gamma r_S\|
 \le \frac{\epsilon\gamma}{4\sqrt n}+nCh\sqrt n
 \le\frac{17}{64}\epsilon\gamma .
\]
Thus $|q^tu-\gamma D_L(S)|\le17\epsilon/64$. Maximizing $q^tu$ on each grid budget and retaining the selected support loses at most $34\epsilon/64$ relative to the scaled optimum in additive units.

\smallskip
\noindent\emph{Separator computation.}
A tree decomposition consists of bags covering all vertices and edges, with the bags of each vertex forming a connected subtree. Root it, make joins binary with identical bags, and insert paths changing one vertex at a time, with empty root and leaves. This costs a polynomial factor. Assign each off-diagonal edge to one bag containing both endpoints, adding an operation there to process that edge once. The diagonal is used only when a vertex is forgotten on the way to the root.

Enumerate $t$ in \eqref{eq:local} first. Each coordinate is a multiple of $h^2$ of magnitude at most $n(B+1)$. For this fixed guess store at each bag the following information:
\begin{enumerate}
\item $(a_i,u_i)$ for each bag vertex, with its sum of $\widehat A_{ij}u_j$ over off-diagonal edges already processed below or at the bag;
\item the number of selected forgotten vertices and the partial sum of $\widehat V_{i,:}^t u_i$ over forgotten vertices.
\end{enumerate}
Keep the maximum contribution to $q^tu$ from forgotten vertices for each record, with a back pointer. An introduced vertex starts with zero edge sum. Processing an edge adds the two directed contributions to the corresponding sums. At a forget step all incident edges have been processed by connectedness. Check \eqref{eq:local} if selected, using also the diagonal. Add the vertex to the totals and the objective. At a join match the common assignments and add the sums, counts and objectives. The two forgotten sets are disjoint, and no edge has been counted twice. Induction on the tree therefore gives precisely the feasible grid maxima after checking the final sum against the guessed $t$ at the root.

Every stored scalar sum is on the same $h^2$ grid in $[-n(B+1),n(B+1)]$. There are $O(w+s+1)$ scalar entries. Even checking every pair of records at a join and enumerating the guesses gives the asserted bound. Tracing back gives all witnesses. Evaluate their scores by \eqref{eq:deletion}.
\end{proof}

\begin{corollary}\label{cor:proxy}
Suppose $\|K_{SS}-L_{SS}\|_{\rm op}\le\tau<\gamma$ for all admissible sets. A proxy witness satisfying $M_j(L)-D_L(S_j)\le b$ gives
\[
 M_j(K)-D_K(S_j)
 \le b+\frac{2\tau\|q\|\|r\|}{\gamma(\gamma-\tau)}.
\]
Here $q,r$ stay fixed when forming the proxy.
\end{corollary}
\begin{proof}
The resolvent identity bounds the difference of the two inverse matrices in \eqref{eq:deletion} by $\tau/(\gamma(\gamma-\tau))$. Apply this to the witness and to a maximizing set for $K$.
\end{proof}

\section{A path algorithm for all budgets}

\begin{theorem}\label{th:path}
If $L$ is tridiagonal after permutation and all admissible $I-L_{SS}$ are positive definite, all $M_j(L)$ and witnessing sets through $k$ are computable in $O(nk^2)$ arithmetic operations and $O(nk)$ storage.
\end{theorem}
\begin{proof}
Precompute the score $b_{i,t}$ for each interval $[i,t]$ of length at most $k$. For a fixed left endpoint, eliminate from the left in $I-L$. Initialize a pivot $d=1-L_{ii}$ and right sides $a=q_i$, $b=r_i$. Add $ab/d$ to the running score. On moving from $t$ to $t+1$ put $e=-L_{t,t+1}$ and replace
\[
 (d,a,b)\ \longleftarrow\
 (1-L_{t+1,t+1}-e^2/d,\ q_{t+1}-ea/d,\ r_{t+1}-eb/d).
\]
The block inverse formula proves the update, with positive pivots. This costs $O(nk)$ in all.

The selected principal system is a direct sum over consecutive runs. Let $F(t,j)$ denote the maximum on the first $t$ vertices using $j$ of them, with value zero for $j=0$ and $-\infty$ for impossible budgets. Put $F(-1,j)=F(0,j)$. For $1\le j\le t$, the final run gives
\[
 F(t,j)=\max\left\{F(t-1,j),\
  \max_{1\le m\le j}
 \left[b_{t-m+1,t}+F(t-m-1,j-m)\right]\right\}.
\]
A stored maximizing alternative at every state recovers the sets.
\end{proof}

In particular a tridiagonal proxy obtained by discarding distant interactions gives an immediate deterministic bracket via Corollary~\ref{cor:proxy}. The maximum absolute row sum of the discarded matrix bounds $\tau$. The algorithm in the accompanying code uses these two results.

\subsection*{Sharp audits for uncertain cross-leverages}
Sometimes only a tridiagonal approximation $L$ and a tolerance $\tau$ are available. Assume $L-\tau I\succeq0$ and $L+\tau I\prec I$, and retain $q,r$ as fixed inputs. Define
\[
 U_j=\sup_{\|K-L\|_{\rm op}\le\tau}M_j(K)
\]
over symmetric matrices. This uncertainty model treats $q,r$ as fixed summaries. If they also vary with $K$, the following is the conditional calculation for the given pair.

\begin{proposition}\label{prop:robust}
For each $S$ put $B_\pm=(I-L_{SS}\mp\tau I)^{-1}$, $C=(B_++B_-)/2$ and $D=(B_+-B_-)/2$. Then
\[
 U_j=\max_{|S|=j}
 \left\{q_S^t C r_S+\sqrt{(q_S^tDq_S)(r_S^tDr_S)}\right\}.
\]
For $q=r$ the single path computation at $L+\tau I$ gives every upper endpoint, and that at $L-\tau I$ gives every lower endpoint. For general contrasts a common scalar $t>0$ gives the upper bound obtained by replacing the square root with
$(tq_S^tDq_S+t^{-1}r_S^tDr_S)/2$. All budgets for this bound, and feasible lower witnesses for $U_j$, cost $O(nk^2)$ operations at fixed $t$.
\end{proposition}
\begin{proof}
For a fixed set $S$, every perturbation of the principal block of norm at most $\tau$ extends by zero. Order reversal under inversion identifies the possible inverses with the entire interval $[B_-,B_+]$. Equivalently they are $C+D^{1/2}ZD^{1/2}$ with $Z$ a symmetric contraction. A reflection taking one normalized transformed vector to the other attains the product of norms. If one vector is zero the term vanishes. The supremum commutes with the finite maximum, proving the formula. In the aligned case the same endpoint matrix is optimal for every set in each direction. For arbitrary $q,r$ the arithmetic--geometric mean bound is additive over runs. Precompute the interval scores by applying the path elimination to the two signs and three bilinear forms, and evaluate the stated formula at each maximizing set to obtain the lower witness.
\end{proof}

The scalar bound can be optimized as a convex function of $\log t$, since each candidate has nonnegative coefficients on $t$ and $1/t$. The optimizing deletion for one particular $t$ need not be best at a different price.

\section{A hardness boundary at constant conditioning}

\begin{theorem}\label{th:hardness}
For each fixed rational $0<\rho\le1/4$, approximating $M_k(K)$ to additive error $\rho\|q\|\|r\|/n^2$ is NP-hard for rational inputs with $X=I$, positive definite penalty, constant diagonal $K_{ii}=1/2$ and $\|K-I/2\|_{\rm op}\le\rho$.
\end{theorem}
\begin{proof}
For a graph with adjacency matrix $G$, set $K=I/2+(\rho/n)G$, $\Omega=K^{-1}-I$, $y=(I-K)^{-1}\mathbf1$ and $c=K^{-1}\mathbf1$. These rational matrices and vectors have polynomial bit size by the determinant formula for inverses. Both $q$ and $r$ are all ones. The spectral assertion follows from the row sums, and $\Omega\succ0$.

For $|S|=k$ the score sums the entries of
$2\sum_{l\ge0}(2\rho G_{SS}/n)^l$. Every term is largest on the complete graph by entrywise monotonicity. A missing edge loses at least $8\rho/n$ from the term $l=1$ alone. Thus the clique score $k/(1/2-(k-1)\rho/n)$ is attained precisely when a $k$-clique exists, and an error of $\rho/n$ distinguishes the two cases. This reduces CLIQUE \cite{K}.
\end{proof}

\section{Sparse designs with ordinary ridge penalty}

The previous reduction employs a matrix penalty. For identity ridge penalty, a more natural graph connects rows with nonzero inner product. This graph can be sparse even though every cross-leverage is nonzero.

\begin{lemma}\label{complement}
If $R=(I-K)^{-1}$ exists, then for $T=S^c$,
\[
 D_K(S)=q^tRr-(Rq)_T^t R_{TT}^{-1}(Rr)_T .
\]
For identity ridge penalty $R=I+XX^t$, $Rq=Xc$ and $Rr=y$.
\end{lemma}
\begin{proof}
The matrix $R-R_{:,T}R_{TT}^{-1}R_{T,:}$ is supported on $S\times S$, where its Schur complement equals $((R^{-1})_{SS})^{-1}$. The other identities follow by multiplying the normal equations.
\end{proof}

Thus for tridiagonal row overlap, one call to Theorem~\ref{th:path} with matrix $I-R$, vectors $-Rq,Rr$ and budget $n$ returns all worst changes by adding $q^tRr$ and reversing the budgets. Forming the dense hat matrix is unnecessary.

\begin{theorem}\label{constantgap}
For each fixed $\epsilon>0$ there is a fixed $\eta>0$ such that estimating $M_k(K)$ with error at most $\eta M_k(K)$ is NP-hard with $\Omega=I$, $q=r=\mathbf1$, and rational $X$ with unit rows, four nonzero entries per row, and $\|XX^t-I\|\le\epsilon$. The row overlap graph has maximum degree three. The assertion also holds with additive tolerance $\eta\|q\|\|r\|$ after decreasing $\eta$.
\end{theorem}
\begin{proof}
Use Berman and Karpinski's degree-three independent set gap \cite[Theorem 3]{BK}. For $n=284m$ it is NP-hard to distinguish independence number greater than $(140-1/4)m$ from less than $(139+1/4)m$. Take $k=\lfloor139.75m\rfloor$. In the latter case every $k$-set induces at least $k/400$ edges for sufficiently large $m$, since deleting one endpoint per edge leaves an independent set.

For a fixed small positive rational $t$ put $a=(1-3t^2)/(1+3t^2)$, $s=2t/(1+3t^2)$ and $u=s^2$, so $a^2+3u=1$. Require $3u\le\epsilon$ and $u\le1/2000$. Give each row a private entry $a$ and one entry of absolute value $s$ per incident edge. Each edge uses one column with opposite signs at the endpoints. Fill unused slots to degree three with private entries $s$. For adjacency matrix $G$ we have $XX^t=I-uG$ and $R=2I-uG$. Put $y=R\mathbf1$, and choose $c$ supported on the private $a$ columns with $Xc=R\mathbf1$. Lemma~\ref{complement} gives $q=r=\mathbf1$.

By the same Schur formula,
\[
 D_K(S)=2k-2u\,|E(S)|-u^2\mathbf1_S^tG_{ST}R_{TT}^{-1}G_{TS}\mathbf1_S ,
\]
where $\mathbf1_S$ denotes the length-$k$ ones vector. The last subtraction lies between zero and $9u^2 k/(2-3u)$. An independent set therefore gives score at least $(2-u/400)k$, whereas the other case gives at most $(2-u/200)k$. Since $M_k\le2k$ and $k/n$ is bounded below, fixed positive tolerances separate these cases.
\end{proof}

\begin{proposition}\label{boundeddegree}
For a matrix $L$ with graph of maximum degree $\Delta\ge1$ and positive definite admissible principal systems, all optimum deletions up to $k$ are found with probability at least $1-\xi$ in
\[
 O\!\left(n(\Delta+k^2)\left\lceil(e(\Delta+1))^k
                   \log((k+1)/\xi)\right\rceil\right)
\]
operations, using adjacency lists. For the row overlap graph of ridge regression the same method optimizes all retained sets of size up to $k$.
\end{proposition}
\begin{proof}
Use random separation \cite{CCC}. Mark each vertex independently with probability $1/(\Delta+1)$. Any specified optimizer has all its vertices marked and its exterior neighbors unmarked with probability at least $(e(\Delta+1))^{-k}$. Then it is a union of connected components of the marked graph. Score each component of size at most $k$ by dense elimination. This costs $O(nk^2)$ since the components are disjoint. Combine their sizes and scores by ordinary zero-one knapsack, using additivity over unconnected blocks. Every proposed solution is feasible. Repeat as displayed, keep the best at each size and use a union bound for one optimizer per size. The retained-set assertion follows from Lemma~\ref{complement}.
\end{proof}

\section*{The deletion curve in random designs}
The Schur term in the proof of Theorem~\ref{constantgap} measures
the effect of the retained rows. To separate its role from that of
the first interaction, take
\[
 X=[I_n\ \ m^{-1/2}Z],\quad \Omega=I,\quad q=-r=\mathbf1 .
\]
Use $Xc=R\mathbf1$, $y=-R\mathbf1$ in Lemma~\ref{complement}.
Let $Z$ have independent identically distributed entries from a fixed
symmetric subgaussian law of variance one. For a symmetric $G$ with independent standard
Gaussian entries above the diagonal and zero diagonal put
\[
 P(a)=\limsup_{n\to\infty} n^{-3/2}
 \E\max_{|S|=\lfloor an\rfloor}\mathbf1_S^t G_{SS}\mathbf1_S .
\]
This fixed-density spin problem is suggested by the high-storage
limit of the Hopfield model (Zhao, arXiv:1108.4771). Here the
maximization also involves a different inverse for every retained set.

\begin{slateconjecture}
If $n/m\to\gamma\in(0,\infty)$, the curve
$n^{-1}M_{\lfloor an\rfloor}(K)$ converges in probability, uniformly
on $0\le a\le1$, to a deterministic continuous $F_\gamma(a)$
independent of the entry law. Moreover
\[
 \lim_{\gamma\downarrow0}\ \sup_{0\le a\le1}
 \left|\frac{F_\gamma(a)+3a}{\sqrt\gamma}-P(a)\right|=0 .
\]
\end{slateconjecture}

\begin{slatequestion}
For standard Gaussian entries and fixed positive $\gamma$, can a
polynomial-time algorithm, given the realized design, return a set
of size $\lfloor an\rfloor$ and a certified upper bound for its
budget within $\epsilon n$ of its score with probability tending to
one, for each fixed $0<a<1$ and $\epsilon>0$? Require the bound to be
valid on every input, allowing a larger gap on exceptional inputs.
\end{slatequestion}

\newpage
\begin{slatequestion}
Can the deterministic approximation in Theorem~\ref{th:width}
be obtained in $f(w,s,B,1/\epsilon,1/\gamma)n^C$ operations for
an absolute $C$, with $\gamma$ now the principal gap in
\eqref{eq:gap}? This would remove both the separator width and the
rank of the correction from the exponent of the sample size.
\end{slatequestion}

\end{document}